\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.12in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\IfFileExists{lmodern.sty}{\usepackage[T1]{fontenc}\usepackage{lmodern}}{}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{xcolor}
\usepackage{booktabs}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\DeclareMathOperator{\OA}{OA}
\DeclareMathOperator{\Ent}{Ent}

\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\RR}{\mathbb R}

\newcommand{\dH}{d_{\mathrm H}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\hypersetup{pdftitle={Linear-size two-thirds resolving sets in ternary Hamming graphs}, pdfauthor={John Tripodo}, pdfsubject={Research preprint}}
\newcommand{\lean}[1]{\texttt{\detokenize{#1}}}
\title{Linear-size two-thirds resolving sets in ternary Hamming graphs}
\author{John Tripodo}
\date{18 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Place a set $S$ of distinct ``landmark'' words in the ternary cube $\{0,1,2\}^d$. We ask that every pair of distinct words in the cube be told apart by at least two thirds of the landmarks, meaning that the two words lie at different Hamming distances from each such landmark. Let $R(d)$ be the smallest possible size of such a set. One-coordinate pairs show that two thirds is the largest fraction that can be demanded, and a classical orthogonal-array argument gives $R(d)\ge2d+1$. We strengthen the lower bound to $R(d)\ge 2d+1+\frac35\log_2 R(d)$ for $d\ge2$, and prove that $R(d)=\Theta(d)$: linearly many landmarks suffice. The landmarks are the rows of a fixed number of independent random blocks, each built from one nonlinear triangular hierarchy of generalized-Hadamard type that contains every scale at once. The proof is existential, and its constant is astronomically large. As a corollary, the fractional metric dimension $3/2$ of $K_3^{\square d}$ is attained by a fractional resolving function with $O(d)$ equal nonzero weights. Both sides of the main theorem have machine-checked proofs in Lean~4 with Mathlib, on the historical toolchain. Appendix~\ref{app:lean} matches the checked statements to the paper.
\end{abstract}
\noindent\textbf{Keywords.} Hamming graphs; robust metric dimension; $k$-resolving sets; fractional metric dimension; orthogonal arrays; generalized Hadamard matrices; entropy concentration.

\section{Introduction}\label{sec:intro}
\subsection{The problem}
Let $Q_d=\F_3^d$ with the Hamming metric $\dH(x,y)=\#\{j\in[d]:x_j\ne y_j\}$. For a set $S\subseteq Q_d$ and distinct $x,y\in Q_d$, call a landmark $w\in S$ \emph{tied} on $\{x,y\}$ when $\dH(w,x)=\dH(w,y)$, and write
\[
T_S(x,y)=\#\{w\in S:\dH(w,x)=\dH(w,y)\}.
\]
A nonempty set $S$ is \emph{two-thirds saturated} if
\begin{equation}\label{eq:def}
3\,T_S(x,y)\le\abs S\qquad\text{for all }x\ne y\text{ in }Q_d,
\end{equation}
that is, at least $2\abs S/3$ landmarks distinguish every pair. Let $R(d)$ be the least size of such a set. Three points about the definition matter throughout. Landmarks are distinct words, with no repetitions or weights. Every pair of the whole cube is tested, not just pairs inside $S$. And a landmark counts once if its two distances differ at all, however large the difference.

The fraction $2/3$ cannot be raised. If $x$ and $y$ differ only in coordinate $j$, the tied landmarks are exactly those whose $j$-th symbol is the third symbol, and the three choices of $\{x_j,y_j\}$ use the three symbols in turn; so some pair has at least $\abs S/3$ ties.

\subsection{Results}
\begin{theorem}[Linear upper bound]\label{thm:upper}
Set
\[
C=41\,164\,800,\qquad t=10\,560\,C=434\,700\,288\,000.
\]
If $d\ge3^t$ and $M$ is the least power of $3$ with $M\ge d$, there is a two-thirds saturated set $S\subseteq\F_3^d$ of exactly $3tM<9td$ distinct words. For $1\le d<3^t$ the whole cube is two-thirds saturated. Hence
\[
R(d)\le Kd\quad(d\ge1),\qquad K=9t+3^{3^t}.
\]
\end{theorem}

\begin{theorem}\label{thm:theta}
For $d\ge2$,
\[
2d+1+\frac35\log_2(2d+1)\ \le\ R(d)\ \le\ Kd.
\]
Consequently $R(d)=\Theta(d)$. Also $R(1)=3$.
\end{theorem}

The word ``linear'' here is about order of growth only. The random construction starts at $d\ge3^{t}$ with $t\approx4.3\times10^{11}$, and below that threshold we use the whole cube. The theorem gives no practical sparse set in any dimension one could write down.

\subsection{Relation to other resolving problems}
Ordinary metric dimension~\cite{JiangPolyanskii,Laird2020} asks for one distinguishing landmark per pair. A $k$-metric generator~\cite{Estrada2015} asks for $k$ of them, with $k$ fixed in advance; here the demand $\lceil2\abs S/3\rceil$ grows with the set being chosen. The weak $k$-metric dimension~\cite{Fernandez2026,Kumar2026} adds up the \emph{sizes} $\abs{\dH(w,x)-\dH(w,y)}$, while~\eqref{eq:def} only counts which of them are nonzero. Fault-tolerant metric dimension~\cite{Hernando2008} asks that resolution survive the loss of one landmark. A two-thirds saturated set survives the loss of any $\lceil2\abs S/3\rceil-1$ landmarks.

The link to fractional resolution is direct. A \emph{fractional resolving function} on a graph $G$ is $g:V(G)\to[0,1]$ with $\sum_{w:\,d(w,x)\ne d(w,y)}g(w)\ge1$ for every pair $x\ne y$. Feng, Lv and Wang~\cite[Theorem~2.5]{Feng2014} showed $\dim_f(K_3^{\square d})=3/2$. Kang, Yero and Yi~\cite{Kang2019} study the fractional version of a fixed requirement $k$. Scaling the indicator of a two-thirds saturated set gives a fractional resolving function for the usual $k=1$ problem, and Theorem~\ref{thm:upper} yields the following.
\begin{corollary}[Sparse optimal fractional support]\label{cor:fractional}
For every $d\ge1$ there is an optimal fractional resolving function of $K_3^{\square d}$, of total weight $3/2$, with $O(d)$ nonzero values, all equal.
\end{corollary}
\begin{proof}
Take $S$ from Theorem~\ref{thm:upper}, put $N=\abs S$, and let $g=3/(2N)$ on $S$ and $0$ elsewhere. Every pair is distinguished by at least $2N/3$ landmarks, so it receives weight at least $1$; the total is $3/2$, and $N\ge3$ gives $g\le1$. For optimality, fix a coordinate and let $W_a$ be the weight on words with symbol $a$ there. A pair differing only in that coordinate, in the two symbols other than $a$, needs $W-W_a\ge1$, where $W$ is the total weight. Summing over $a$ gives $2W\ge3$.
\end{proof}

The definitions, the orthogonal-array bound, generalized Hadamard (Di\c{t}\u{a}-type) matrices~\cite{Dita2004}, the entropy method~\cite{BLM2013} and the fractional value $3/2$~\cite{Feng2014} are all earlier work. What the paper adds is the construction of Section~\ref{sec:hierarchy} and the probabilistic argument showing that it is two-thirds saturated with only $O(d)$ rows.

\subsection{How the proof goes}
The landmarks are the rows of $t$ independent random blocks, each a $3M\times d$ array over $\F_3$.
\begin{enumerate}
\item \emph{Block design} (Section~\ref{sec:hierarchy}). Each block comes from one random triangular hierarchy of phase tables. Every realization is a strength-two orthogonal array with distinct rows, and rows from different blocks rarely coincide.
\item \emph{Tools} (Section~\ref{sec:tools}). Two standard estimates: the largest atom of a lazy $\pm1$ walk, and a one-sided entropy concentration inequality.
\item \emph{One scale, one pattern} (Section~\ref{sec:phase}). Fix the coordinates where $x$ and $y$ differ (the \emph{support}, of size $r$) and how they differ. At a scale where many support columns sit alone in their group, the free phases behave like an orthonormal system, and the fraction of tied rows exceeds $5/16$ only with tiny probability.
\item \emph{Occupancy} (Section~\ref{sec:occupancy}). A random placement of the support columns leaves at least half of them alone in their group, except with tiny probability.
\item \emph{One block} (Section~\ref{sec:oneblock}). Picking the scale from $r$ combines Steps 3 and 4 into a single tail bound for each pattern.
\item \emph{All pairs at once} (Section~\ref{sec:union}). With $t$ independent blocks, a union over supports and patterns finishes the proof. No union over scales is needed, because each block already contains every scale.
\end{enumerate}
Section~\ref{sec:lower} proves the lower bound in Theorem~\ref{thm:theta}.

\subsection{Notation and constants}
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Symbol & Meaning\\
\midrule
$M=3^m$ & least power of $3$ with $M\ge d$, so $M/3<d\le M$\\
$V=\F_3^m$ & column labels; $j\mapsto v_j$ is a random injection $[d]\to V$\\
$3M$ & rows per block, indexed by $(u,z)\in V\times\F_3$\\
$t$ & number of independent blocks; $\abs S=3tM$\\
$r$ & support size of the pair $x,y$\\
$A=3^\ell,\ B=M/A$ & group size and number of groups at scale $\ell$\\
$s$ & number of support columns alone in their group at scale $\ell$\\
$Z$ & fraction of tied rows in one block\\
$C=41\,164\,800$ & concentration constant, $C=2\cdot80\,400\cdot16^2$\\
$c=(32C)^{-1}$ & one-block exponent in~\eqref{eq:blocktail}\\
$L=\log(eM/r)$ & sparsity of the support\\
\bottomrule
\end{tabular}
\end{center}

\section{The random block}\label{sec:hierarchy}
For $M=3^m$ write $V=\F_3^m$. Each independently sampled block is determined by a uniformly random injection $j\mapsto v_j$ of the $d$ coordinate labels into $V$, independent uniform column shifts $c_j\in\F_3$, and independent uniformly sampled full tables
\[
g_\ell:\F_3^\ell\times\F_3^{m-\ell}\longrightarrow\F_3,
\qquad 1\le\ell<m.
\]
For $u,v\in V$, define
\begin{equation}\label{eq:H}
H(u,v)=u\cdot v+\sum_{\ell=1}^{m-1} g_\ell(u_{\le\ell},v_{>\ell}),
\end{equation}
and the $3M$ \emph{rows} indexed by $(u,z)\in V\times\F_3$:
\begin{equation}\label{eq:row}
L_{(u,z),j}=z+c_j+H(u,v_j).
\end{equation}
All scales live in the same hierarchy. The block is a nonlinear deformation of the character table $u\cdot v$, in the spirit of Di\c{t}\u{a}'s parametrized complex Hadamard matrices~\cite{Dita2004}.

\begin{lemma}[Strength two and distinct rows]\label{lem:oa}
For $m\ge1$ every realization is an $\OA(3M,d,3,2)$ with $3M$ distinct rows whenever $M/3<d\le M$.
\end{lemma}
\begin{proof}
For two different column indices $v,v'$ take their \emph{last} differing coordinate $k$. In $H(u,v)-H(u,v')$, the terms with $\ell\ge k$ cancel, and terms with $\ell<k$ do not depend on $u_k$. The dot product retains nonzero coefficient $v_k-v_k'$ at $u_k$; therefore each difference value occurs $M/3$ times. Averaging the common global shift $z$ gives a uniform joint distribution in every two-column projection, establishing OA2 and OA1.

For different row indices $u,u'$, instead take their \emph{first} differing coordinate $k$. Terms with $\ell<k$ cancel; terms with $\ell\ge k$ exclude $v_k$. Thus $H(u,v)-H(u',v)$ is balanced as $v$ varies by its nonzero linear $v_k$ term. All selected columns could have a prescribed constant row difference only if they fitted into a fiber of exactly $M/3$ slots, impossible as $d>M/3$. Rows with equal $u$ and unequal $z$ are obviously different.
\end{proof}

Minimality of $M$ always gives $M/3<d\le M$. Two rows in different independent blocks coincide with probability $3^{-d}$ after conditioning on all phase tables and injections, by the independent column shifts. Hence, for $t$ blocks,
\begin{equation}\label{eq:collision}
\Prob(\text{some cross-block collision})
\le {t\choose2}(3M)^2 3^{-d}.
\end{equation}
We never delete repeated rows; we only use realizations that have none.

\section{Two probability tools}\label{sec:tools}
Let $X_i$ be independent uniform random variables on $\{-1,0,1\}$, and $p_s$ the maximum atom of $\sum_{i=1}^sX_i$.
\begin{lemma}[Lazy ternary walk]\label{lem:atoms}
The sum distribution is symmetric and unimodal; $p_1=p_2=1/3$, $p_s$ is nonincreasing, $p_s\le7/27$ for $s\ge3$, and $p_s\le s^{-1/2}$ for all $s\ge1$.
\end{lemma}
\begin{proof}
Convolution by the uniform three-point kernel preserves symmetry and unimodality and cannot increase the maximum atom. At $s=3$ the central mass is $7/27$. For the square-root bound the characteristic function is $\psi(\theta)=(1+2\cos\theta)/3$. On $\abs\theta\le2\pi/3$,
$0\le\psi(\theta)\le\exp[-4\theta^2/(3\pi^2)]$; on the complement of that interval in $[-\pi,\pi]$, $\abs{\psi}\le1/3$. Fourier inversion and the Gaussian integral give
\[
p_s\le\frac{\sqrt{3\pi}}{4\sqrt{s}}+\frac{3^{-s}}3\le\frac1{\sqrt{s}},
\]
using $\sqrt{3\pi}/4<4/5$ and $5\sqrt{s}\le3^{s+1}$.
\end{proof}

The next inequality is standard~\cite[Theorem~6.7]{BLM2013}. We include the short derivation so that the constants can be checked.
\begin{lemma}[One-sided product concentration; \cite{BLM2013}]\label{lem:entropy}
For independent finite variables $W_i$, let $F=F(W)$ be real and put $F_i(W_{-i})=\min_{w_i}F(W)$. If, pointwise, $\sum_i(F-F_i)^2\le v$, then for $v>0$ and $u\ge0$,
\begin{equation}\label{eq:entropy}
\Prob(F\ge\E F+u)\le\exp[-u^2/(2v)].
\end{equation}
If $v=0$, $F$ is constant.
\end{lemma}
\begin{proof}
Finite-product entropy tensorization for $e^{\lambda F}$ and the comparison with $e^{\lambda F_i}$ give, for $\lambda\ge0$,
\[
\Ent(e^{\lambda F})\le\sum_i\E\!\left[e^{\lambda F}\bigl(\lambda(F-F_i)-1+e^{-\lambda(F-F_i)}\bigr)\right]
\le\frac{\lambda^2v}{2}\E e^{\lambda F},
\]
using $e^{-x}+x-1\le x^2/2$ for $x\ge0$. Writing $K(\lambda)=\log\E e^{\lambda F}$ and integrating $\lambda K'-K\le\lambda^2v/2$ yields $K(\lambda)\le\lambda\E F+\lambda^2v/2$. Optimize Markov's bound at $\lambda=u/v$.
\end{proof}

\section{One scale: ties from singleton phases}\label{sec:phase}
Fix an active support of size $r$ and an ordered endpoint pattern. In each coordinate the ordinary difference of Hamming distances has one of six forms
\[
\epsilon_j f(L_j+b_j),\quad
\epsilon_j\in\{\pm1\},\quad b_j\in\F_3,\quad
f(0)=0,\ f(1)=1,\ f(2)=-1.
\]

For a split $1\le\ell<m$ write $A=3^\ell$, $B=M/A$. Group the injected support columns by suffix $v_{>\ell}$; let $s$ count the labels in \emph{singleton} suffix groups. Assume $s\ge3$. Condition on the injection and all random variables \emph{except} the $As$ entries $g_\ell(a,y)$ whose suffix $y$ is singleton and whose prefix $a\in\F_3^\ell$. They remain independent uniform phases. Occupancy depends only on the injection and does not bias them.

For each fixed prefix $a$, the phase of a singleton column has form
\[
H((a,b),v_j)=\alpha_j(a)+g_\ell(a,y_j)+K_a(b,y_j),
\]
where $K_a$ is the conditioned triangular suffix matrix
\[
K_a(b,y)=b\cdot y+\sum_{k=\ell+1}^{m-1}
 g_k((a,b)_{\le k},(0,y)_{>k}).
\]
Distinct suffix-column differences remain balanced by the last-differing-coordinate argument. Under the conditioning, the non-singleton columns contribute fixed integers $T_{a,b,z}$.

Represent the three phase choices by $w_h=(2/\sqrt3)(\sin(2\pi h/3),\cos(2\pi h/3))\in\RR^2$. Their pairwise Euclidean distances are two. The singleton sum can be written $Dw$, where $w$ contains $As$ two-dimensional blocks. To see the normalization, let $\theta_q=2\pi q/3$. The coefficient vector for an active phase $h$ with fixed offset $q$ is
$\epsilon(\cos\theta_q,\sin\theta_q)$, since its scalar product with $w_h$ is $\epsilon f(h+q)$. For a fixed suffix row $b$, summing the outer products of one coefficient vector over the three global shifts gives $(3/2)I_2$. For two distinct singleton columns, summing mixed outer products over $z$ gives $3/2$ times a rotation by the signed difference of the offsets, multiplied by the two endpoint signs. The difference runs through each residue equally often over $b$ by suffix balance. The three rotations sum to zero. Different prefixes have disjoint row supports. Thus
\begin{equation}\label{eq:gram}
D^\mathsf{T}D=\frac{3B}{2}I_{2As},\qquad N=3AB.
\end{equation}

Let $Z$ be the fraction of tied rows. If $s\ge400$, define $\phi(x)=e^{-100x^2}$ and the smooth majorant
\[
F(w)=\frac1N\sum_{a,b,z}
 \phi\!\left(\frac{(Dw+T)_{a,b,z}}{\sqrt{s}}\right).
\]
On the three allowed phase states, $Z\le F$. From $\sup\abs{\phi'}^2\le100$, $\sup\abs{\phi''}\le200$, and~\eqref{eq:gram}, at \emph{all} real phase vectors,
\begin{equation}\label{eq:derivative}
\norm{\nabla F}^2\le\frac{100}{2As},\qquad
\norm{\nabla^2_{ii}F}_{\mathrm{op}}\le\frac{100}{As}.
\end{equation}
A one-block phase replacement moves at most two units. Taylor's theorem along the \emph{whole} line segment, summing over all $As$ blocks, gives the coordinate-minimum energy
\begin{equation}\label{eq:energy}
\sum_i(F-F_i)^2\le8\norm{\nabla F}^2+\frac{8\cdot100^2}{As}
\le\frac{80\,400}{As}.
\end{equation}
For each row the remaining random singleton sum is a translated $s$-step ternary walk. Lemma~\ref{lem:atoms} and the decreasing Gaussian lattice sum bound therefore show
\begin{equation}\label{eq:expect}
\E F\le\frac1{\sqrt s}\sum_{n\in\mathbb Z}e^{-100n^2/s}
\le\frac1{\sqrt{s}}+\sqrt{\pi/100}<\frac14.
\end{equation}
Apply~\eqref{eq:entropy} with $u=1/16$ and~\eqref{eq:energy}. Since $C=2\cdot80\,400\cdot16^2$,
\begin{equation}\label{eq:phasehigh}
\Prob(Z>5/16\mid\text{conditioned data})\le e^{-As/C}.
\end{equation}
For $3\le s<400$ the tie fraction is $Z=A^{-1}\sum_a Z_a$, with independent entire prefix-slice fractions $Z_a\in[0,1]$ of means at most $p_s\le7/27$. Replacing a slice changes $Z$ by at most $1/A$. Since $5/16-7/27=23/432>1/20$, Lemma~\ref{lem:entropy} gives
\[
\Prob(Z>5/16)\le e^{-A/800}\le e^{-As/C}.
\]
Thus, \emph{for every $s\ge3$ and every fixed endpoint pattern and conditioned data},
\begin{equation}\label{eq:phaseall}
\boxed{\Prob(Z>5/16)\le\exp[-As/C].}
\end{equation}

\section{Occupancy without replacement}\label{sec:occupancy}
For $3\le r\le M/2$, the $r$ support labels are uniformly injected into $M$ slots partitioned into $B$ suffix groups of size $A$. Occupancy is \emph{good} if $s\ge\max(3,r/2)$. Otherwise at least $r/2$ labels belong to nonsingleton groups; the same conclusion holds in edge cases $r=3,4$. A group of size $k\ge2$ contains $\lfloor k/2\rfloor\ge k/3$ disjoint pairs, hence bad occupancy forces a matching of $h=\lceil r/6\rceil$ disjoint label pairs in common groups.

The number of possible matchings is at most
\[
\frac{r^{2h}}{2^h h!}\le(3er)^h.
\]
Fix a matching. Expose anchor slots and all unmatched slots, then the mate slots sequentially. Each mate has at most $A-1$ eligible positions in its anchor's group and at least $M-r+1$ available slots overall. These bounds remain true when anchors share groups. Thus
\begin{equation}\label{eq:occupancy}
\Prob(\text{bad occupancy})
\le (3er)^h\bigl(A/(M-r+1)\bigr)^h
\le\left(\frac{18Ar}{M}\right)^h.
\end{equation}
The labels are placed without replacement, and the count respects that.

\section{One block}\label{sec:oneblock}
Set $L=\log(eM/r)\ge1$ and $c=(32C)^{-1}$, with $M\ge3^t$. For a \emph{fixed} support size $r\ge3$ and its endpoint pattern we prove
\begin{equation}\label{eq:blocktail}
\Prob(Z>5/16)\le e^{-crL}.
\end{equation}
The scale below is a deterministic function of $r$ in the already sampled hierarchy.

\emph{Sparse range $L\ge24$.} Choose $A$ as the least power of three at least $L$. Then $L\le A<3L<M/3$ (because $L<\log M$ and $9\log M\le M$ for $M\ge81$); thus $1\le\ell<m$ is legal. Also $r/M=e^{1-L}<1/2$, and
\[
\log(54L)+1\le\frac L2\qquad(L\ge24),
\]
so $18Ar/M\le e^{-L/2}$. The occupancy failure~\eqref{eq:occupancy} is at most $e^{-rL/12}$. Good occupancy has $s\ge\max(3,r/2)$, whence~\eqref{eq:phaseall} is at most $e^{-rL/(2C)}$. Summing gives $2e^{-rL/(2C)}$. Since $rL\ge3\log(eM/3)>3(t-1)$, the gigantic fixed $t=10\,560C$ absorbs the factor two to prove~\eqref{eq:blocktail}.

\emph{Dense range $L<24$.} Condition on all hierarchy tables and the injection, and vary the independent column shifts $c_j$ for the $r$ active labels. In the preceding Gram calculation take $A=1$, $B=M$, $s=r$ and use $c_j$ as the phase of column $j$. The fixed offsets are $H(u,v_j)+b_j+z$. The difference of two offsets is balanced over $u$ by the last-differing-coordinate argument. The Gram identity is therefore deterministic under this conditioning. For each fixed row the active phases remain independent uniform symbols, as required by the expectation estimate. No independence between different rows is used. Here $r>M/e^{23}>400$, so the upper tail is $e^{-r/C}\le e^{-crL}$ because $L<24<32$. Here the randomness used is the column shifts.

\section{All pairs: proof of Theorem~\ref{thm:upper}}\label{sec:union}
Concatenate the rows of $t$ independently sampled complete blocks. If their total tie fraction exceeds $1/3$, more than $t/33$ blocks have tie fraction greater than $5/16$, as
\[
\frac5{16}+\frac{1-5/16}{33}=\frac13.
\]
Let $h_0=\lfloor t/33\rfloor+1$. Block independence and~\eqref{eq:blocktail} bound a fixed-pattern failure by
\[
{t\choose h_0}e^{-ch_0rL}\le2^te^{-ch_0rL},
\qquad ch_0>10.
\]
There are at most ${d\choose r}6^r\le(6eM/r)^r\le e^{3rL}$ endpoint patterns (a support of size $r$ and one of six forms per coordinate). Therefore all support sizes $r=3,\ldots,d$ fail with probability at most
\begin{equation}\label{eq:union}
2^t\sum_{r=3}^d e^{-7rL}<\frac14.
\end{equation}
Indeed, $rL\ge3\log(eM/3)\ge\tfrac32\log M$, there are at most $M$ summands, and $2^t\le M$, so the left side is at most $M^{-17/2}$. No union over scales is needed, because every block contains every scale.

For support sizes one and two the exact OA2 condition gives tie fraction $1/3$ in each block without any random failure. By~\eqref{eq:collision}, $M<3d$, $t\le d$, and $d\ge3^t>50$, the collision failure probability is at most
\[
\frac{81}{2}d^4 3^{-d}<\frac14.
\]
The sum of the endpoint and collision failure probabilities is below $1/2$. A realized outcome therefore has \emph{all} endpoint inequalities and \emph{exactly} $3tM$ distinct rows.

For each smaller positive $d$, take the full $3^d$-vertex cube. The tie proportion for a pair with $r\ge1$ differing coordinates is the central atom of an $r$-step ternary walk, at most $1/3$ by Lemma~\ref{lem:atoms}. Since $d<3^t$, this choice has $\abs S=3^d\le3^{3^t}d$. Theorem~\ref{thm:upper} follows.\qed

\section{The lower bound}\label{sec:lower}
We include the lower bound so that the paper is complete. Its last step is a polynomial dimension count of the kind used for spherical codes~\cite{DGS1977}.

\begin{lemma}[Forced OA2]\label{lem:forced}
Every nonempty two-thirds saturated $S\subseteq\F_3^d$ with $d\ge2$ is a ternary strength-two orthogonal array, so $9\mid\abs S$ and $\abs S\ge2d+1$.
\end{lemma}
\begin{proof}
Write $N=\abs S$. Pairs differing only at coordinate $i$ require each of the three possible \emph{omitted} symbol counts to be at most $N/3$; since these counts sum to $N$, each equals $N/3$. For two distinct coordinates form the frequency matrix $(n_{ab})_{a,b\in\F_3}$ with marginals $N/3$. A support-two endpoint pair has tie cells forming the graph of a permutation of three symbols. All six permutations arise from suitable ordered endpoint pairs. Each corresponding diagonal sum is at most $N/3$; averaging over the six permutations gives exactly $N/3$, so every diagonal sum is equal. Subtracting the two sums obtained by a $2\times2$ permutation swap gives $n_{ab}+n_{a'b'}=n_{ab'}+n_{a'b}$. Together with uniform marginals this forces $n_{ab}=N/9$ for every cell. Consequently $9\mid N$.

For each of the $d$ ternary columns, the two-dimensional space of centered real column-contrast functions on the $N$ rows is orthogonal to constants and, by OA2, to every other column-contrast space. Thus the $N$-dimensional real row-function space contains an orthogonal direct sum of dimensions $1+2d$, proving Rao's bound $N\ge2d+1$.
\end{proof}

\begin{proposition}[Logarithmic excess]\label{prop:rao}
If $d\ge2$ and $S$ is saturated of size $N$, then
\[
N\ge2d+1+\frac35\log_2N
\ge2d+1+\frac35\log_2(2d+1).
\]
\end{proposition}
\begin{proof}
Let $h=N-(2d+1)$. Choose regular-simplex vectors representing the ternary symbols, of norm one and pairwise inner product $-1/2$. Concatenate the $d$ coordinate vectors of each row, obtaining an $N\times2d$ matrix $X$. OA2 gives $X^\mathsf T\mathbf1=0$ and $X^\mathsf TX=(N/2)I$. The complementary orthogonal projector
\[
H=I-J/N-(2/N)XX^\mathsf T
\]
has rank $h$, is orthogonal to $\mathbf1$, and has diagonal $h/N$. Its integral Gram matrix $G=NH$ has entries
\[
G_{ij}=N\ind_{i=j}+3\dH(s_i,s_j)-(2d+1),\quad G_{ii}=h,
\]
where $s_1,\dots,s_N$ are the words of $S$. Represent $G_{ij}=v_i\cdot v_j$ with vectors $v_i\in\RR^h$ of squared norm $h$. If $v_i=v_j$ for $i\ne j$, then equality of the two rows of $G$ implies $\dH(s_i,s_k)=\dH(s_j,s_k)$ for every $k\notin\{i,j\}$: the pair $s_i,s_j$ is distinguished by only the two landmarks $s_i,s_j$. Saturation would require at least $2N/3>2$ distinguishing landmarks because $d\ge2$ implies $9\mid N$ and $N\ge9$. Thus the $v_i$ are distinct and in particular $h>0$.

Since $3\mid N$, for unequal $i,j$ each inner product $G_{ij}$ is congruent to $h$ modulo three. Equal norms and noncoincidence therefore imply
\[
v_i\cdot v_j\in\{h-3,h-6,\dots,h-3s\},\qquad
s=\left\lfloor\frac{2h}{3}\right\rfloor.
\]
The polynomials
\[
P_i(x)=\prod_{a\in\{h-3,\dots,h-3s\}}
\frac{v_i\cdot x-a}{h-a}
\]
have degree at most $s$ and satisfy $P_i(v_j)=\ind_{i=j}$. Hence $N$ such polynomials are linearly independent in the real polynomial space of degree at most $s$ in $h$ variables, of dimension ${h+s\choose s}$. Thus
\[
N\le{h+s\choose s}\le2^{h+s}\le2^{5h/3},
\]
so $h\ge\tfrac35\log_2N$. The sharper classical spherical dimension bound is also available, but not needed here. This proves Proposition~\ref{prop:rao}, and Theorem~\ref{thm:theta} follows with Theorem~\ref{thm:upper}. For $d=1$ the one-coordinate argument forces each symbol to occur $N/3$ times, so $R(1)=3$.
\end{proof}

\section{Scope}\label{sec:scope}
Theorem~\ref{thm:upper} is an existence result. It gives no useful numerical constant, no deterministic choice of an $O(d)$ set, no practical way to certify all pairs, no sharp coefficient for $R(d)$, and no extension to alphabets other than $\F_3$. Its nonlinear blocks are different from linear orthogonal-array cosets, and the paper makes no claim about those.

\appendix
\section{Paper-to-Lean map}\label{app:lean}
The existence part of Theorem~\ref{thm:upper} has a machine-checked proof in Lean~4 (version 4.31.0-rc1) with Mathlib. The final statement is
\begin{center}
\lean{Campaign.GlobalHamming.exists_linear_hamming_saturating_sets}
\end{center}
and reads (in ASCII), with \lean{hammingDist} the coordinate-disagreement count from Mathlib,
\begingroup\small\begin{verbatim}
exists K : Nat, forall d : Nat, 0 < d -> exists S : Finset (Fin d -> ZMod 3),
  S.Nonempty /\ S.card <= K*d /\
  forall x y, x != y ->
    2*S.card <= 3*(S.filter (fun w => hammingDist w x != hammingDist w y)).card
\end{verbatim}\endgroup
A \lean{Finset} has no repeated elements, so landmarks are distinct, as in the paper. Writing $D_S(x,y)=\abs S-T_S(x,y)$ for the number of distinguishing landmarks, the last line is $2\abs S\le3D_S(x,y)$, which is~\eqref{eq:def}. So the Lean theorem is exactly ``$R(d)\le Kd$ for some $K$''. The proof inside Lean uses $K=9t+3^{3^t}$ with the same $t$. The theorem has no hypotheses about samplers, probability or analysis.

The table matches the paper to the Lean modules. Module names are as in the source package.
\begin{center}
\small
\begin{tabular}{@{}p{0.36\linewidth}p{0.58\linewidth}@{}}
\toprule
Paper & Lean modules\\
\midrule
Hierarchy~\eqref{eq:H}, rows~\eqref{eq:row}, Lemma~\ref{lem:oa} & \lean{Triangular}, \lean{Balance}, \lean{OrthogonalArray}, \lean{DistinctRows}\\
Lemma~\ref{lem:atoms} (walk atoms) & \lean{Kernels}, \lean{LazyBinomial}, \lean{ActualWalk}, \lean{ShiftedAtoms}\\
Lemma~\ref{lem:entropy} (concentration) & \lean{EntropyTensor}, \lean{ProductEntropy}, \lean{Herbst}, \lean{Concentration}\\
Gram identity~\eqref{eq:gram} & \lean{SuffixBalance}, \lean{TernaryBasis}, \lean{SliceGram}, \lean{BlockGram}\\
Energy~\eqref{eq:derivative}--\eqref{eq:energy} & \lean{GaussianTaylor}, \lean{GramEnergy}, \lean{CoordinateEnergy}, \lean{ActualTriangularBudget}\\
Phase tail~\eqref{eq:expect}--\eqref{eq:phaseall} & \lean{GaussianLattice}, \lean{LargePhaseTail}, \lean{SmallSliceExpectation}, \lean{ConditionalPhaseTail}, \lean{FullTableTail}\\
Occupancy~\eqref{eq:occupancy} & \lean{FiberPairing}, \lean{BadOccupancyMatching}, \lean{WithoutReplacement}, \lean{ActualOccupancyUnion}\\
One-block tail~\eqref{eq:blocktail} & \lean{SparseScale}, \lean{DenseColumnPhases}, \lean{UniformBlockTail}\\
Union~\eqref{eq:union}, collisions~\eqref{eq:collision} & \lean{PatternCounting}, \lean{AverageThreshold}, \lean{EndpointUnion}, \lean{CollisionLaw}, \lean{GoodFamily}\\
Small supports, Hamming distance bridge & \lean{SmallSupports}, \lean{PatternPhysicalJoin}\\
Whole cube for $d<3^t$ & \lean{FullCubeSaturation}\\
Theorem~\ref{thm:upper}, all $d$ & \lean{SetAdmission}, \lean{LargeAdmission}, \lean{ThresholdGlue}, \lean{GlobalSaturation}\\
\bottomrule
\end{tabular}
\end{center}
The upper-bound proof in Lean differs from the text in the following ways. It uses the coarser endpoint bound $2/M^5<1/4$ in place of $M^{-17/2}$, and the collision bound $324d^4<3^d$ for $d\ge50$. It proves Lemma~\ref{lem:atoms} by comparison with symmetric unimodal kernels instead of Fourier inversion. And its hierarchy type carries an unused level-zero table, which the dense range never uses; there, as in the text, the randomness comes from the column shifts. The historical upper-bound build reports only the standard axioms (\lean{propext}, \lean{Classical.choice}, \lean{Quot.sound}).

A separate Lean~4.35.0 check of \lean{Lower.lean} proves Lemma~\ref{lem:forced} via \lean{TernaryLower.oa2}, \lean{TernaryLower.nine_dvd} and \lean{TernaryLower.rao}. For a fixed row $u$, set $z_i(w)=3\ind_{w_i=u_i}-1$. The product $z_i z_j$ is three times the sum of two tie indicators minus two, using the two endpoint orientations on the symbols other than $u_i,u_j$. Its sum over $S$ is therefore nonpositive. Similarly $z_i^2+2z_i$ sums to at most $2N$ by a single-coordinate test. Hence $\sum_{w\in S}(1+\sum_i z_i(w))^2\le N(2d+1)$, while the term at $u$ is $(2d+1)^2$. Varying the reference symbols gives zero mean for the contrasts and their mixed products, which yields uniform two-column counts. 
The lower argument is also now compiled on the historical Lean~4.31.0-rc1
pin. Using rational ternary contrasts, it proves the two identities for the
complementary projector and derives the integer count and real logarithmic
inequality. The module \lean{HammingPublication} combines the archived
linear existence theorem with the unconditional lower theorem for these
same distinct landmark sets. The companion
\lean{HammingManuscriptCorollaries} proves the displayed lower bound with
$\log_2(2d+1)$ and proves $R(1)=3$.
The fractional-support corollary remains a written argument.

\paragraph{AI assistance.}
OpenAI Codex agents helped develop and check mathematical arguments,
write Lean proofs and prepare this manuscript.
The formal proofs cover the main two-sided theorem; auxiliary material
not listed in the paper-to-Lean map is given in the text.

\end{document}